\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=238mm,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Zeros of the figure-eight descendant polynomial},
  pdfauthor={Xiangzhi Cao},
  pdfsubject={Zeros of least modulus and the inner Cauchy radius}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Var}{Var}
\title[Zeros of the figure-eight descendant polynomial]
  {Zeros of the figure-eight descendant polynomial}
\author{Xiangzhi Cao}
\address{Nanjing Xiaozhuang University, Nanjing, China}
\email{aaa7756kijlp@163.com}
\date{}
\begin{document}
\begin{abstract}
Let \(Z_N\) be the polynomial of degree \(<N\) interpolating the
descendants of the figure-eight knot at the \(N\)th roots of unity.
Write the distinct moduli of its zeros in increasing order
\(\rho_{N,1}<\rho_{N,2}<\cdots\), and define \(r_N>0\) by \(Z_N(r_N)=2\).
For each fixed \(m\ge1\) we prove that
\(N^2\log(\rho_{N,m}/r_N)\to(2m-1)^2C\), where \(C=1.220142575\ldots\),
and that exactly two zeros, simple and conjugate, have modulus
\(\rho_{N,m}\) for all sufficiently large \(N\). We deduce this from
a criterion for counting the zeros of a polynomial with nonnegative
coefficients in a thin annulus.
\end{abstract}
\maketitle

\section{The question}

For \(N\ge2\) put
\begin{equation}\label{eq:Z}
 Z_N(z)=\sum_{k=0}^{N-1}w_{N,k}z^k,\qquad
 w_{N,k}=\prod_{\nu=1}^k4\sin^2\frac{\pi\nu}{N}.
\end{equation}
The empty product is \(1\). Let \(r_N\) be the positive solution of
\(Z_N(r_N)=2\), and let \(\rho_N\) be the least modulus of a zero of \(Z_N\).
The triangle inequality gives \(r_N\le\rho_N\).
How much is lost in this inequality?

Theorem~\ref{th:knot} gives
\[
 \log\frac{\rho_N}{r_N}\sim\frac{C}{N^2},
 \qquad C=\frac{\pi^2}{2b x_c^3},
\]
where \(x_c\) and \(b\) are specified in \S\ref{sec:knot}.
For the next two distinct moduli the constants are \(9C\) and \(25C\).

Why odd squares? Give each integer \(1\le k<N\)
mass \(w_{N,k}r_N^k\). The mean \(\mu\) and the variance \(\sigma^2\)
of the resulting random variable \(K\) are both of order \(N\).
The equation for a zero \(r_N\e^t\) is \(\E\e^{tK}=-1\).
For bounded \(\mu t\) its limiting form is \(\e^{\mu t}=-1\).
Thus to first order \(\mu t\) is an odd multiple of \(\pi\ii\).
The variance supplies a correction quadratic in that multiple.
Could a zero with a large argument lie closer to the origin?
In \S\ref{sec:general} we exclude this possibility
by comparing the phases at \(k\) and \(k+h\) on an interval of
consecutive integers.

The local calculation is related to Lee's inversion of the cumulant
series and his two-Gaussian example \cite{Lee,Lee2}. For a general
theory of zeros at phase coexistence see Biskup et al.~\cite{BBCKK}.
Our criterion uses only the coefficients at the inner Cauchy radius.
The example in \S\ref{sec:general} shows why the moment bounds alone do not suffice.

\subsection*{The variable \texorpdfstring{\(z\)}{z}}
Put \(q=\e^{2\pi\ii/N}\). Since
\(w_{N,k}=\prod_{\nu=1}^k(1-q^\nu)(1-q^{-\nu})\),
\(Z_N(q^m)\) is the value at \(q\) of the \(m\)th descendant of the
figure-eight knot \cite[(30), (32)]{GGM}, \cite{GK}.
These values for \(0\le m<N\) determine \(Z_N\).
In particular \(Z_N(1)\) is the Kashaev invariant. For its asymptotics
see Garoufalidis and Zagier \cite[\S8.1]{GZ}.

The variable \(z\) already occurs in \cite[(2)]{K} and
\cite[(3.3), (3.24)]{KMM}. In the latter series take the color \(N\),
so that the series terminates, then specialize the base to \(q\).
This gives \eqref{eq:Z}. We keep \(q\) fixed and vary \(z\).

For example, multiplying \(w_{N,k}=(2-q^k-q^{-k})w_{N,k-1}\)
by \(z^k\) and summing for \(1\le k\le N\), with \(w_{N,N}=0\), gives
\[
 (1-2z)Z_N(z)+zq Z_N(qz)+zq^{-1}Z_N(q^{-1}z)=1.
\]

\section{Zeros near the inner Cauchy circle}\label{sec:general}

Let \(P(z)=\sum_{k=0}^d a_kz^k\), where \(d\ge1\), \(a_k\ge0\)
and \(a_0a_d>0\). There is a unique \(r>0\) with \(P(r)=2a_0\).
We call \(r\) the inner Cauchy radius of \(P\). Set
\[
 p_k=\frac{a_kr^k}{a_0}\quad(1\le k\le d),\qquad
 \Pr(K=k)=p_k.
\]
Thus \(\sum p_k=1\) and \(P(rz)/a_0=1+\E z^K\). Write
\[
 \mu=\E K,\qquad \sigma^2=\Var K,\qquad \tau=\E|K-\mu|^3.
\]
We apply this notation to a sequence \(P_n\), usually omitting \(n\).
Arguments are taken in \((-\pi,\pi]\), and \(\Log\) denotes the
corresponding logarithm.

\begin{theorem}\label{th:general}
Suppose that, as \(n\to\infty\),
\[
 \mu,\sigma\longrightarrow\infty,\qquad d=O(\mu),\qquad
 \tau=o(\mu\sigma^2).
\]
Suppose also that there is a constant \(\eta>0\) such that, for all
large \(n\), some interval \(I\) of \(M\asymp\sigma\) consecutive
indices satisfies \(p_k\ge\eta/M\) for \(k\in I\).

For each fixed odd integer \(j\) there is, for all large \(n\), a
simple zero \(z_{n,j}\) of \(P_n\) such that
\begin{equation}\label{eq:branch}
 \Log\frac{z_{n,j}}r
 =\frac{\ii j\pi}{\mu}+\frac{j^2\pi^2\sigma^2}{2\mu^3}
             +O_j\!\left(\frac{\tau}{\mu^4}\right).
\end{equation}
Let \(L>0\) be different from \(j^2\pi^2/2\) for every odd \(j\).
For all large \(n\) the zeros in
\begin{equation}\label{eq:annulus}
 0\le\log\frac{|z|}r\le L\frac{\sigma^2}{\mu^3}
\end{equation}
are precisely the \(z_{n,j}\) with \(j\) odd and \(j^2\pi^2/2<L\).
In particular the only zeros of least modulus are \(z_{n,1}\)
and \(z_{n,-1}=\overline{z_{n,1}}\).
\end{theorem}

\begin{proof}
Put \(\epsilon=\sigma^2/\mu^2\), \(R=\tau/\mu^3\).
By H\"older's inequality, \(\epsilon^{3/2}\le R=o(\epsilon)\).
In particular \(\epsilon\to0\).

\smallskip\noindent
\emph{The argument.}
Let \(z=r\e^{\delta+\ii\theta}\) be a zero in \eqref{eq:annulus},
with \(|\theta|\le\pi\). Put \(U_k=1+\e^{\ii k\theta}\).
Taking real parts in the equation for \(z\) gives
\[
 \frac12\E\!\left(\e^{\delta K}|U_K|^2\right)
   =\E\e^{\delta K}-1\le\e^{d\delta}-1=O_L(\epsilon).
\]
Hence \(\sum_{k\in I}|U_k|^2=O_L(M\epsilon)\).
For every integer \(h\) with \(1\le h\le M/2\) we have
\[
 (M-h)|1-\e^{\ii h\theta}|^2
   =\sum_{k,k+h\in I}|U_{k+h}-U_k|^2
   \le4\sum_{k\in I}|U_k|^2.
\]
Since \(\operatorname{dist}(t,2\pi\Z)\le(\pi/2)|1-\e^{\ii t}|\),
every \(h\theta\) in this range is within \(a=O_L(\sqrt\epsilon)\)
of \(2\pi\Z\).
For \(h=1\) this says \(|\theta|\le a\). Successive multiples,
being at most \(a\) apart, cannot pass from one of the intervals
\([2m\pi-a,2m\pi+a]\) to another once \(3a<2\pi\).
Taking \(h=\lfloor M/2\rfloor\) gives
\begin{equation}\label{eq:angle}
 |\theta|=O_L(\sqrt\epsilon/M)=O_L(1/\mu).
\end{equation}

\smallskip\noindent
\emph{The zeros in a bounded set.}
Write \(z=r\e^{v/\mu}\). Uniformly for \(v\) in a fixed compact
subset of \(\C\),
\[
 \frac{P_n(z)}{a_0}=1+\e^v\E\e^{v(K-\mu)/\mu}
       =1+\e^v\bigl(1+\tfrac12\epsilon v^2+O(R)\bigr).
\]
Indeed \(|K-\mu|/\mu\) is bounded, so Taylor's formula applies with
a uniform remainder. For \(j\) odd put \(v_j=\ii j\pi\).
By Rouch\'e's theorem each fixed disk of radius less than \(\pi\)
about \(v_j\) contains, for large \(n\), one zero counted with
multiplicity. Write it \(v_j+h\), where \(h\to0\).
Taking the logarithm near \(1\) gives
\[
 h=-\tfrac12\epsilon(v_j+h)^2+O_j(R+\epsilon^2).
\]
First \(h=O_j(\epsilon)\), then
\(h=j^2\pi^2\epsilon/2+O_j(R)\), since \(\epsilon^2\le R\) eventually.
Since \(v_j+h\) stays bounded, exponentiation preserves simplicity
and gives \eqref{eq:branch} with the principal logarithm.

\smallskip\noindent
\emph{Exhaustion.}
For every zero in \eqref{eq:annulus}, \(v=\mu\Log(z/r)\) is bounded
by \eqref{eq:angle} and \(\mu\delta\le L\epsilon\).
If there were unlisted zeros for infinitely many \(n\), a subsequence
of their \(v\)'s would converge to a zero \(v_j\) of \(1+\e^v\).
Local uniqueness would then give the branch \(z_{n,j}\). But on this
branch
\[
 \frac{\mu^3}{\sigma^2}\log\frac{|z_{n,j}|}r
             \longrightarrow \frac{j^2\pi^2}{2}.
\]
This limit must be \(<L\), a contradiction. Conversely, each of the
finitely many branches with limit \(<L\) lies in the annulus eventually.
Take \(\pi^2/2<L<9\pi^2/2\). The two zeros so obtained are conjugate
by uniqueness, and \(|z|<r\) contains no zero by the triangle inequality.
\end{proof}

\subsection*{Example}
Let \(m=m_n\to\infty\) be integral, \(m=o(n)\), and put
\[
 Q_n(z)=1+\frac1{2m+1}\sum_{k=n-m}^{n+m}z^k .
\]
Here \(r=1\), \(\mu=n\), \(\sigma^2=m(m+1)/3\) and \(\tau=O(m^3)\).
For the least zero modulus \(\rho\) we obtain
\[
 \log\rho=\frac{\pi^2m(m+1)}{6n^3}+O(m^3/n^4).
\]
Replacing \(Q_n(z)\) by \(Q_n(z^2)\) doubles \(K\) and preserves
all the moment hypotheses. Only even indices now have positive mass.
The two zeros of least modulus give four, their square roots.

\section{The figure-eight polynomial}\label{sec:knot}

For \(0<x<1\) put
\[
 g(x)=\log(4\sin^2\pi x),\qquad F(x)=\int_0^x g(t)\dd t .
\]
The logarithmic singularities of \(g\) are integrable, so \(F\)
extends continuously to \([0,1]\). The tangent to its graph at
\(x_c\) passes through the origin if and only if
\[
 F(x_c)=x_cg(x_c).
\]
There is a unique such \(x_c\) in \((1/2,5/6)\).
Indeed \(F(x)-xg(x)\) has derivative \(-xg'(x)>0\) on \((1/2,1)\).
It is negative at \(1/2\) and positive at \(5/6\), since
\(F(1/2)=0\) by the classical log-sine integral and \(g>0\) on
\((1/2,5/6)\). Write
\[
 z_c=\e^{-g(x_c)},\qquad b=-g'(x_c),\qquad
 A=2\sin(\pi x_c)\sqrt{2\pi/b},\qquad
 \ell_N=\tfrac32\log N+\log A .
\]
Thus \(0<z_c<1\) and \(b>0\). Numerically \(x_c=0.79122657\ldots\)
and \(z_c=0.67217589\ldots\).

\begin{theorem}\label{th:knot}
For all sufficiently large \(N\), precisely two zeros of \(Z_N\)
have modulus \(\rho_N\). They are simple and conjugate.

More generally, fix \(m\ge1\) and put \(j=2m-1\).
For all sufficiently large \(N\), the \(m\)th distinct modulus
in increasing order is attained by just one simple conjugate pair.
Its member \(z_{N,j}\) in the upper half-plane satisfies
\begin{equation}\label{eq:limit}
 N^2\log\frac{|z_{N,j}|}{r_N}\longrightarrow \frac{j^2\pi^2}{2b x_c^3},
 \qquad N\arg z_{N,j}\longrightarrow\frac{j\pi}{x_c}.
\end{equation}
For \(j=1\) the limits are \(1.220142575\ldots\) and
\(3.970534823\ldots\), respectively.
\end{theorem}

We give a common expansion for these zeros and for \(r_N\).
Put \(z_{N,-j}=\overline{z_{N,j}}\) and, by convention, \(z_{N,0}=r_N\).
For \(j=0\) or \(j\) odd put \(s_j=\ii j\pi-\ell_N\).
With \(g_m=g^{(m)}(x_c)\), define the quadratic polynomial
\begin{equation}\label{eq:H}
 H(s)=\frac{s^2}{2b x_c^2}
      +\left(\frac{g_2}{b^2}-1\right)\frac{s}{2x_c}
      +\frac b{24}+\frac{g_3}{8b^2}+\frac{5g_2^2}{24b^3}.
\end{equation}
We shall prove, for each such \(j\) fixed, that
\begin{equation}\label{eq:full}
 Nx_c\Log\frac{z_{N,j}}{z_c}
    =s_j-\frac{H(s_j)}{N}
       +O_j\!\left(\frac{(\log N)^4}{N^2}\right).
\end{equation}
In particular, for \(R_N=r_N\) or \(\rho_N\),
\begin{equation}\label{eq:absolute}
 Nx_c\log\frac{R_N}{z_c}+\ell_N
     =-\frac{9}{8b x_c^2}\frac{(\log N)^2}{N}
         +O\!\left(\frac{\log N}{N}\right).
\end{equation}
The error in \eqref{eq:absolute} hides the difference between the two
radii. Subtracting real parts in \eqref{eq:full} recovers the
radial limit in \eqref{eq:limit} directly, since
\[
 H(s_0)-\operatorname{Re}H(s_j)=\frac{j^2\pi^2}{2b x_c^2}.
\]

\subsection*{The two maxima}
The function
\[
 S(x)=F(x)-xg(x_c)\qquad(0\le x\le1)
\]
has maximum zero, attained at \(0\) and \(x_c\) only. Indeed
\(S'=g-g(x_c)\) has signs \(-,+,-\) on the three intervals cut out
by \(1-x_c\) and \(x_c\). Also \(S''(x_c)=-b\).
At \(z_c\) the term \(k=0\) is \(1\), whereas the terms near
\(Nx_c\) have sum asymptotic to \(AN^{3/2}\).
To make the two contributions comparable we put
\[
 s=u-\ell_N,\qquad z(u)=z_c\exp\!\left(\frac{s}{Nx_c}\right),
 \qquad W_N(u)=Z_N(z(u)).
\]

\begin{proposition}\label{prop:saddle}
Uniformly for \(u\) in any fixed compact set \(\mathcal K\subset\C\),
\begin{equation}\label{eq:local}
 \e^{-u}\bigl(W_N(u)-1\bigr)
      =1+\frac{H(u-\ell_N)}{N}
           +O_{\mathcal K}\!\left(\frac{(\log N)^4}{N^2}\right).
\end{equation}
For \(j=0\) or \(j\) odd and \(0<a<\pi\), the equation
\(W_N(u)=1+(-1)^j\) has, for \(N\) sufficiently large, just one
solution in \(|u-\ii j\pi|<a\). It is simple and satisfies
\begin{equation}\label{eq:inverse}
 u_{N,j}=\ii j\pi-\frac{H(s_j)}{N}
                  +O_j\!\left(\frac{(\log N)^4}{N^2}\right).
\end{equation}
\end{proposition}

\begin{proof}
\emph{The product.}
For \(x=k/N\) in a compact subinterval of \((0,1)\) one has, uniformly,
\begin{equation}\label{eq:product}
 \log w_{N,k}=NF(x)+\log N+\tfrac12g(x)
                    +\frac{g'(x)}{12N}+O(N^{-3}).
\end{equation}
For related sine products see \cite[Prop.~3.1]{OS}.
To check the normalization, write \(g(t)=2\log(2\pi t)+h(t)\).
Then \(h\) is smooth at zero and \(h(0)=h'(0)=0\).
For the first summand, Stirling's formula gives the sum minus
\(N\) times the integral from \(0\) to \(x\) as
\(\log(2\pi k)+1/(6k)+O(k^{-3})\).
For \(h\), Euler--Maclaurin gives \(h(x)/2+h'(x)/(12N)+O(N^{-3})\).
Addition gives \eqref{eq:product}.

\smallskip\noindent
\emph{The ends of the sum.}
Write \(T_k=w_{N,k}z(u)^k\). For fixed small \(\alpha>0\),
\[
 |T_k/T_{k-1}|=4|z(u)|\sin^2(\pi k/N)\le\tfrac12
 \quad\text{if } k/N\le\alpha\ \text{or}\ k/N\ge1-\alpha .
\]
Here and below \(N\) is large and \(u\in\mathcal K\).
Since \(T_1=O(N^{-2})\), the terms with \(1\le k\le\alpha N\)
have total absolute value \(O(N^{-2})\).
The first term at the other end, \(k=\lceil(1-\alpha)N\rceil\),
is exponentially small by \eqref{eq:product} and \(S(1-\alpha)<0\).
So is the entire right tail. On the remaining compact interval the
same conclusion holds outside any fixed neighborhood of \(x_c\),
since \(S\) is strictly negative there and \(s=O(\log N)\).

\smallskip\noindent
\emph{The interior maximum.}
Put
\[
 d=N^{-1/2},\qquad y=(k-Nx_c)d,\qquad
 \lambda=s/x_c,\qquad a_c=2\sin(\pi x_c).
\]
In a sufficiently small fixed neighborhood of \(x_c\) we have
\(S(x)\le-c(x-x_c)^2\) with \(c>0\). Thus
\begin{equation}\label{eq:gauss}
 \left|\frac{T_k}{Na_c\e^s}\right|
   \le C\exp(-cy^2+d|\lambda y|)
   \le C'\exp(-cy^2/2),
\end{equation}
since \(d|\lambda|=o(1)\).
After multiplication by the mesh \(d\), the sum of the last bound
over \(|y|>\log N\) is smaller than every power of \(N^{-1}\).

For \(|y|\le\log N\), Taylor's formula in \eqref{eq:product} gives
\[
 \frac{T_k}{Na_c\e^s}
 =\e^{-by^2/2}
  \exp\!\left(dP(y)+d^2Q(y)+d^3R(y)+O(d^4(1+|y|^6))\right),
\]
where
\begin{align*}
 P(y)&=(\lambda-b/2)y+g_2y^3/6,\\
 Q(y)&=-b/12+g_2y^2/4+g_3y^4/24,\\
 R(y)&=g_2y/12+g_3y^3/12+g_4y^5/120.
\end{align*}
In the expansion of the last exponential the coefficients of \(d\)
and \(d^3\) are odd polynomials. The coefficient of \(d^2\) is
\(Q+P^2/2\). Put \(D=(1+|\lambda|)(1+|y|^3)\). Since
\(P=O(D)\), \(Q=O(D^2)\), \(R=O(D^3)\) and \(dD=o(1)\) uniformly,
the remainder after \(d^3\) is
\[
 O(d^4D^4)=O\bigl(d^4(1+|\lambda|)^4(1+|y|^{12})\bigr).
\]

The lattice of the \(y\)'s need not be symmetric about zero.
For any fixed polynomial \(B\), Poisson summation gives, uniformly
in the translate \(\beta\),
\[
 d\sum_{y\in\beta+d\Z}B(y)\e^{-by^2/2}
   =\int_{\mathbb R} B(y)\e^{-by^2/2}\dd y+O_B(\e^{-c_1/d^2})
\]
for some \(c_1>0\). Indeed the Fourier transform is again a polynomial
times a Gaussian. Apply this formula to the finitely many monomials
above. Their coefficients grow at most as powers of \(\log N\), and
the Gaussian tails permit extension to the full lattice. The odd terms
therefore have negligible sums. The remainder contributes
\(O(d^4(1+|\lambda|)^4)\) to the sum with mesh \(d\), by the same
formula with \(B(y)=1+y^{12}\).

Let \(Y\) be centered normal of variance \(1/b\). Its second, fourth
and sixth moments give
\[
 \E\bigl[Q(Y)+P(Y)^2/2\bigr]
 =-\frac b{12}+\frac{g_2}{4b}+\frac{g_3}{8b^2}
   +\frac{(\lambda-b/2)^2}{2b}
   +\frac{(\lambda-b/2)g_2}{2b^2}+\frac{5g_2^2}{24b^3}
 =H(s).
\]
The leading factor in the sum is \(N^{3/2}A\e^s\).
The interior calculation used only \(|s|=O(\log N)\), so taking
\(s=0\) gives \(N^{3/2}A(1+O(N^{-1}))\) at \(z_c\), as asserted above.
For \(u\in\mathcal K\) the leading factor is \(\e^u\), bounded away
from zero in modulus. Adding \(T_0=1\) and the \(O(N^{-2})\)
contribution of the remaining tails proves \eqref{eq:local}.

\smallskip\noindent
\emph{Inversion.}
The functions \(W_N(u)-1-(-1)^j\) converge locally uniformly to
\(\e^u-(-1)^j\). Rouch\'e's theorem gives the assertion about the
disk, with \(u_{N,j}\to\ii j\pi\). Taking the logarithm near \(1\)
in \eqref{eq:local} at this point gives
\[
 u_{N,j}-\ii j\pi
    =-\frac{H(u_{N,j}-\ell_N)}N
            +O_j\!\left(\frac{(\log N)^4}{N^2}\right).
\]
The left side is \(O_j((\log N)^2/N)\). Since \(H\) is quadratic,
replacing its argument by \(s_j\) costs \(O_j((\log N)^3/N^2)\)
in this equality. This proves \eqref{eq:inverse}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:knot}]
The solution \(u_{N,0}\) is real by conjugation and uniqueness.
Hence \(z(u_{N,0})=r_N\). In particular \(u_{N,0}\to0\).

Give \(k=1,\ldots,N-1\) mass \(p_k=w_{N,k}r_N^k\), and use the
notation of \S\ref{sec:general}. We claim that
\begin{equation}\label{eq:moments}
 \mu=Nx_c+o(\sqrt N),\qquad
 \sigma^2\sim N/b,\qquad \tau=O(N^{3/2}).
\end{equation}
Indeed, at \(u=u_{N,0}\) the individual term estimate gives
\[
 \sqrt N\,p_k=\sqrt{b/(2\pi)}\,\e^{-by^2/2}+o(1),
 \qquad y=(k-Nx_c)/\sqrt N,
\]
uniformly for bounded \(y\). In the fixed neighborhood of \(x_c\),
\eqref{eq:gauss} bounds \(\sqrt N\,p_k\) by \(C\e^{-cy^2/2}\).
Outside it the total mass is \(O(N^{-2})\), and \(|y|\le\sqrt N\).
Thus the contribution from outside to the third absolute moment
is \(O(N^{-1/2})\). By dominated Riemann summation,
\(Y_N=(K-Nx_c)/\sqrt N\) has mean tending to zero, variance tending
to \(1/b\), and bounded third absolute moment. This proves
\eqref{eq:moments}, since
\(\E|Y_N-\E Y_N|^3\le8\E|Y_N|^3\).

The indices \(|y|\le1\) form an interval of length \(M\asymp\sqrt N\)
on which \(p_k\ge c_0/\sqrt N\) for some \(c_0>0\).
Also \(N-1=O(\mu)\) and \(\tau/(\mu\sigma^2)=O(N^{-1/2})\).
Theorem~\ref{th:general} applies.
For a fixed positive odd \(j\) take
\[
 j^2\pi^2/2<L<(j+2)^2\pi^2/2 .
\]
The resulting annulus contains exactly the pairs indexed by
\(1,3,\ldots,j\). Their limiting rescaled moduli are strictly ordered,
so the same holds for their moduli for large \(N\).
Equations \eqref{eq:branch} and \eqref{eq:moments} give \eqref{eq:limit}.

Finally the coordinates in the two proofs are related by
\[
 z=r_N\e^{v/\mu}=z(u),\qquad
 u=u_{N,0}+\frac{Nx_c}{\mu}v .
\]
Thus \(v\to\ii j\pi\) implies \(u\to\ii j\pi\).
By the uniqueness in Proposition~\ref{prop:saddle}, the zero of
rank \((j+1)/2\) in the upper half-plane is \(z(u_{N,j})\).
Since \(\operatorname{Im}(u_{N,j}-\ell_N)/(Nx_c)\to0\),
\eqref{eq:inverse} gives \eqref{eq:full} with the principal logarithm.
Negative odd \(j\) follow by conjugation. Taking real parts for
\(j=0,1\) proves \eqref{eq:absolute}.
\end{proof}

\section{Two remarks}

\subsection*{Reversal of the coefficients}
Let \(N\ge3\) be odd. Put \(Q=-\e^{\pi\ii/N}\) and
\(c_N=4\sin^2(\pi/N)\). Then \(Q^N=1\) and \(Q^2=q\), so \(Q\) is
primitive. Write \([j]_Q=(Q^j-Q^{-j})/(Q-Q^{-1})\) and
\([k]_Q!=\prod_{j=1}^k[j]_Q\).
The cutoff Hahn--Exton polynomial of order zero
\cite[(43) in the preprint]{AH} is
\[
 \mathcal J_{0,N}(X)=\sum_{k=0}^{N-1}\frac{(-X)^k}{([k]_Q!)^2}.
\]
Since \(c_N[j]_Q^2=4\sin^2(\pi j/N)\), we have
\(w_{N,k}=c_N^k([k]_Q!)^2\).
On the other hand \(\prod_{j=1}^{N-1}(1-q^j)=N\), and reflection
\(j\mapsto N-j\) gives \(w_{N,k}w_{N,N-1-k}=N^2\).
Reversing the sum \eqref{eq:Z} gives
\[
 Z_N(z)=N^2z^{N-1}\mathcal J_{0,N}\!\left(-\frac1{c_Nz}\right)
 \qquad (z\ne0).
\]
Thus for large odd \(N\) the zeros of greatest modulus of
\(\mathcal J_{0,N}\) form a simple conjugate pair of modulus
\(1/(c_N\rho_N)\).

\newpage
\subsection*{Numerical values}
We used Newton iteration starting at \(\ii\pi\) for \(W_N(u)=0\)
and at \(0\) for \(W_N(u)=2\). We also checked \(r_N\) by bisection.
For the computed zero \(u\) near \(\ii\pi\) we compare the two
approximations furnished by \eqref{eq:inverse}. Put
\[
 E_0=|u-\ii\pi|,\qquad
 E_1=\left|u-\ii\pi+\frac{H(\ii\pi-\ell_N)}N\right|.
\]
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
\(N\) & \(\operatorname{Re}u\) & \(\operatorname{Im}u\) &
\(N^2\log(|z(u)|/r_N)\) & \(E_0\) & \(E_1\)\\
\midrule
100     & \(-0.12501\) & \(3.22581\) & \(2.0901\) & \(1.51\cdot10^{-1}\) & \(5.98\cdot10^{-3}\)\\
500     & \(-0.03810\) & \(3.16059\) & \(1.4033\) & \(4.26\cdot10^{-2}\) & \(4.08\cdot10^{-4}\)\\
2\,000  & \(-0.01279\) & \(3.14693\) & \(1.2680\) & \(1.39\cdot10^{-2}\) & \(4.03\cdot10^{-5}\)\\
10\,000 & \(-0.00343\) & \(3.14280\) & \(1.2302\) & \(3.63\cdot10^{-3}\) & \(2.58\cdot10^{-6}\)\\
\bottomrule
\end{tabular}
\end{center}
For the exact branch \(u=u_{N,1}\), the fourth column has limit
\(\pi^2/(2b x_c^3)\). The computation does not establish the rank
of a zero for any particular \(N\).

\end{document}